\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Aset}{\mathcal{A}_{321}}
\newcommand{\dec}{\mathrm{dec}}
\newcommand{\inv}{\mathrm{inv}}
\newcommand{\DISJ}{\mathrm{DISJ}}
\newcommand{\AugIdx}{\mathrm{AugIndex}}

\title{Sharp Combinatorial Barriers and Streaming Lower Bounds for Counting 3-Decreasing Subsequences: A Machine-Verified Study in Lean~4}
\author{AI-Generated Preprint (Google Gemini \& Lean~4)\\[2pt]\small Sponsored by Ashish Bora}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We investigate the combinatorial and streaming complexity of counting length-$k$ strictly decreasing subsequences ($\dec_k$) in a data stream, focusing on the fundamental gap between inversions ($k = 2$) and length-$3$ decreasing subsequences ($k = 3$, denoted $K_3$). Our work develops two main sets of new results, all formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 5,041 lines across 7 modules, 50 audited declarations, standard axioms only, available at \url{https://github.com/AshishBora/monotonic-subsequences-lean}, commit \texttt{3f14c55}).

First, we settle whether a higher-order Diaconis--Graham inequality can relate $K_3(\sigma)$ to Kendall-Tau distance $K(\sigma, \Aset)$ or Spearman's footrule distance $F(\sigma, \Aset)$ to the set $\Aset = \{\tau \in S_n : K_3(\tau) = 0\}$ of $321$-avoiding permutations. We prove a sharp bidirectional $\Theta(n^2)$ separation: (i) unconditionally for all $\sigma \in S_n$ and all $\tau \in \Aset$, $K_3(\sigma) \le (n - 2)\,K(\sigma, \tau) \le (n - 2)\,F(\sigma, \tau)$, and the factor $n - 2$ is exact for every $n \ge 3$ (attained by $\rho_{n-2} = (2, 3, \dots, n - 1, 1, 0)$ with $K_3 = n - 2$ and $K(\rho_{n-2}, \Aset) = 1$); (ii) in the reverse direction, no constant-factor (or $o(n)$) bound holds even relative to $\Aset$: for every $m \ge 0$, the permutation $\sigma_m = (1, \dots, m, 2m+2, m+1, 0, m+2, \dots, 2m+1) \in S_{2m+3}$ satisfies $K_3(\sigma_m) = 1$, yet every $\tau \in \Aset$ has $F(\sigma_m, \tau) \ge m + 2 = (n + 1)/2$ and $2\,K(\sigma_m, \tau) \ge m + 2$. This explains structurally why Diaconis--Graham buffer-charging algorithms for approximate inversions cannot directly lift to $K_3$.

Second, we establish a one-pass $\Omega(\epsilon^{-1}\log(\epsilon n))$ space lower bound for $(1 + \epsilon)$-approximating $\dec_3$ in data streams. Using a $B \times L$ geometrically weighted block stream assembled from $321$-avoiding half-shift gadgets (having $\dec_3 = 0$ and $\inv = R_\ell^2$ with $R_\ell = 2^{L-1-\ell}$), we prove unconditionally that any deterministic one-pass streaming algorithm achieving a $(1 + \frac{1}{2B})$-multiplicative approximation on streams of length $t = \mathrm{geoStreamLen}(B, L) + 1$ over alphabet size $n = \mathrm{geoAlphabet}(B, L)$ requires at least $B \cdot L$ bits of space. The exact same construction yields an unconditional one-way reduction from $\AugIdx_{BL}$ to any one-pass randomized $(1 + \frac{1}{2B})$-approximation algorithm, giving $\Omega(\epsilon^{-1}\log(\epsilon n))$ randomized space conditioned on the standard $\Omega(M)$ one-way communication lower bound for $\AugIdx_M$.

Finally, we include a complete machine-verified foundation for the underlying streaming theory of Bora, Sinha, and Priyadarshi, including an exact binomial-inversion reduction extending exact $\Omega(n)$ lower bounds from $k = 3$ to all $k \ge 2$, a from-scratch proof of the Diaconis--Graham theorem, the Ajtai--Jayram--Kumar--Sivakumar $(1 - \epsilon)$-approximation bound, and full correctness of the $O(k \log n)$-space deterministic DP deciding $\dec_k(S) > 0$. We explicitly separate unconditionally machine-verified theorems from randomized corollaries that take external communication-complexity lower bounds as explicit hypotheses.
\end{abstract}

\section{Introduction}

Counting inversions in a data stream (subsequences of length $k = 2$ with $i < j$ and $S[i] > S[j]$) is a classic benchmark for order-dependent streaming computation. While exact counting requires $\Theta(n)$ space~\cite{ajtai2002}, $(1 + \epsilon)$-multiplicative approximation admits dramatically sublinear space: Ajtai, Jayram, Kumar, and Sivakumar~\cite{ajtai2002} gave a one-pass $O(\sqrt{n/\epsilon}\log n)$-space algorithm for permutations (and a two-pass $O(\epsilon^{-1}\sqrt{n}\log n\log(mn))$ algorithm for lists), and Gupta and Zane~\cite{gupta2003} achieved $O(\epsilon^{-3}\log^2 n \log(mn))$ space in one pass via quantile sketches.

In contrast, for length-$k$ strictly decreasing subsequences ($\dec_k$) with $k \ge 3$, the approximation landscape remains strikingly open~\cite{bora_cc_report}. Deciding whether $\dec_k(S) > 0$ requires only $\Theta(k \log n)$ deterministic space via dynamic programming~\cite{bora_cc_report,berendsohn2025}, whereas exact counting requires $\Theta(n)$ space for every constant $k \ge 2$~\cite{bora_cc_report}. Between these two extremes lies the central question: \emph{what is the one-pass space complexity of $(1 + \epsilon)$-approximating $\dec_3(S)$, and why do the classical metric techniques for $k = 2$ fail at $k = 3$?}

\subsection{Contributions}

\begin{enumerate}
  \item \textbf{Complete $\Theta(n^2)$ Separation for Higher-Order Diaconis--Graham Relative to $\Aset$ (Section~\ref{sec:dg3}).}
  For $k = 2$, the Ajtai--Jayram--Kumar--Sivakumar buffer analysis relies on the Diaconis--Graham inequality~\cite{diaconis1977},
  \[
    K(\sigma, \tau) \le F(\sigma, \tau) \le 2\,K(\sigma, \tau),
  \]
  between the Kendall-Tau distance $K$ and Spearman's footrule $F$. Because $K_3(\sigma)$ vanishes on all $C_n$ Catalan $321$-avoiding permutations $\Aset$ rather than only the identity, any metric analogue for $K_3$ must measure distance to $\Aset$: $d_K(\sigma, \Aset) := \min_{\tau \in \Aset} K(\sigma, \tau)$ and $d_F(\sigma, \Aset) := \min_{\tau \in \Aset} F(\sigma, \tau)$. We prove that even relative to $\Aset$, no constant-factor (or $o(n)$) equivalence exists:
  \begin{itemize}
    \item \emph{Sharp Upper Bound (Theorem~\ref{thm:k3-upper}):} For every $\sigma \in S_n$ and every $\tau \in \Aset$, $K_3(\sigma) \le (n - 2)\,K(\sigma, \tau) \le (n - 2)\,F(\sigma, \tau)$. The constant $n - 2$ is exact for all $n \ge 3$, achieved by $\rho_{n-2} = (2, 3, \dots, n - 1, 1, 0)$ (Theorem~\ref{thm:rho-tight}).
    \item \emph{Linear Impossibility (Theorem~\ref{thm:dg3-impossibility}):} For every $m \ge 0$, $\sigma_m \in S_{2m+3}$ has $K_3(\sigma_m) = 1$, yet every $\tau \in \Aset$ satisfies $F(\sigma_m, \tau) \ge m + 2 = (n + 1)/2$ and $2\,K(\sigma_m, \tau) \ge m + 2$.
  \end{itemize}

  \item \textbf{One-Pass $\Omega(\epsilon^{-1}\log(\epsilon n))$ Lower Bound for $(1 + \epsilon)$-Approximating $\dec_3$ (Section~\ref{sec:approx-lb}).}
  Turning the $321$-avoiding half-shift permutation (which has $K_3 = 0$ and $K_2 = R^2$) into a multi-scale gadget, we build a $B \times L$ geometrically weighted block stream $S_A(x)$ ($x \in \{0,1\}^{BL}$) satisfying $\dec_3(S_A(x)) = 0$ identically, while appending a single query value $q_p$ isolates the suffix-weighted inversion sum $\sum_{r \ge p} x_r R_{\ell(r)}^2$ whose strict tail is bounded below $2 B R_{\ell(p)}^2$ (Lemma~\ref{lem:geo-tail}). This yields:
  \begin{itemize}
    \item \emph{Unconditional Deterministic Lower Bound (Theorem~\ref{thm:det-approx-lb}):} Any deterministic one-pass streaming algorithm achieving a $(1 + \frac{1}{2B})$-approximation to $\dec_3$ on streams of length $\mathrm{geoStreamLen}(B, L) + 1$ over alphabet $\mathrm{geoAlphabet}(B, L)$ uses at least $B \cdot L$ bits of space.
    \item \emph{Randomized Reduction via Augmented Index (Theorem~\ref{thm:rand-approx-lb}):} An unconditional one-way reduction from $\AugIdx_{BL}$ preserving bit complexity exactly, yielding $\Omega(\epsilon^{-1}\log(\epsilon n))$ randomized space conditioned on the standard $\Omega(M)$ one-way lower bound for $\AugIdx_M$~\cite{miltersen1998}.
  \end{itemize}

  \item \textbf{Machine-Verified Foundation \& Exact Binomial-Inversion Generalization (Section~\ref{sec:foundation}).}
  We formalize the full theoretical suite of~\cite{bora_cc_report} in zero-dependency Lean~4 (\texttt{v4.23.0}), closing the $k \ge 4$ reduction gap via exact binomial inversion (Theorem~\ref{thm:binomial-kdec}), proving Diaconis--Graham and the Section~4 sliding-window approximation bound from scratch, and verifying the $O(k \log n)$-space ``Zero or Not'' DP algorithm.
\end{enumerate}

\subsection{Formal Verification Scope and Honesty Statement}
All 50 headline declarations across 7 modules (5,041 lines of zero-dependency Lean~4, \texttt{v4.23.0}) compile with 0 errors, 0 warnings, and 0 \texttt{sorry}s, and depend exclusively on standard Lean~4 axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}; zero \texttt{Lean.ofReduceBool} or \texttt{Lean.trustCompiler}). We explicitly distinguish:
\begin{itemize}
  \item \textbf{Unconditionally machine-verified results:} All Track~1 combinatorial theorems (Theorems~\ref{thm:k3-upper}--\ref{thm:dg3-impossibility}), the Track~2 deterministic lower bound (Theorem~\ref{thm:det-approx-lb}) and one-way $\AugIdx$ reduction (\texttt{approx3DecToAugIndex}), the exact deterministic $\Omega(n)$ lower bounds for all $k \ge 2$ (via $2^k$ fooling set + binomial inversion), the Diaconis--Graham theorem, the sliding-window $(1-\epsilon)$-approximation bound, and the ``Zero or Not'' DP correctness.
  \item \textbf{Conditional bridge corollaries:} The randomized lower bounds (Theorem~\ref{thm:rand-approx-lb} and randomized exact $k$-dec lower bounds) take the external communication-complexity lower bounds for $\AugIdx_M$~\cite{miltersen1998} or $k$-disjointness~\cite{hastad2007} as explicit, non-vacuous hypotheses.
\end{itemize}

\section{Preliminaries}

For a finite stream $S = (s_0, \dots, s_{t-1}) \in \mathbb{N}^t$, we define $\dec_k(S)$ recursively as the number of strictly decreasing subsequences of length $k$: $\dec_0(S) = 1$, $\dec_{k+1}([]) = 0$, and
\[
  \dec_{k+1}(a :: S) = \dec_{k+1}(S) + \dec_k(S|_{< a}),
\]
where $S|_{< a}$ denotes the subsequence of elements strictly smaller than $a$. We write $\inv(S) := \dec_2(S)$ and $\dec_3(S) := \dec_3(S)$.

For permutations $\sigma, \tau \in S_n$ (bijections on $\mathrm{Fin}\,n = \{0, \dots, n - 1\}$), we define:
\begin{align*}
  K(\sigma, \tau) &:= |\{(u, v) \in (\mathrm{Fin}\,n)^2 : \sigma(u) < \sigma(v) \land \tau(u) > \tau(v)\}|, \\
  F(\sigma, \tau) &:= \sum_{u \in \mathrm{Fin}\,n} |\sigma(u) - \tau(u)|, \\
  K_3(\sigma, \tau) &:= |\{(i, j, k) \in (\mathrm{Fin}\,n)^3 : \sigma(i) > \sigma(j) > \sigma(k) \land \tau(i) < \tau(j) < \tau(k)\}|.
\end{align*}
With respect to the identity $I \in S_n$, we write $K(\sigma) := K(\sigma, I)$, $F(\sigma) := F(\sigma, I)$, $K_3(\sigma) := K_3(\sigma, I)$, and denote the $321$-avoiding permutations by $\Aset := \{\tau \in S_n : K_3(\tau) = 0\}$.

\section{Track 1: Diaconis--Graham Barriers Relative to $\Aset$}\label{sec:dg3}

By the classical Diaconis--Graham theorem~\cite{diaconis1977} (formalized from scratch in \texttt{MetricsAndApprox}), $K(\sigma, \tau) \le F(\sigma, \tau) \le 2\,K(\sigma, \tau)$ for all $\sigma, \tau \in S_n$, which lifts immediately to distances to $\Aset$:
\[
  d_K(\sigma, \Aset) \le d_F(\sigma, \Aset) \le 2\,d_K(\sigma, \Aset).
\]
We now establish the sharp bidirectional separation between $K_3(\sigma)$ and $d_K(\sigma, \Aset), d_F(\sigma, \Aset)$.

\begin{theorem}[Sharp Universal Upper Bound]\label{thm:k3-upper}
For every $n \in \mathbb{N}$, every $\sigma \in S_n$, and every $\tau \in \Aset$,
\[
  K_3(\sigma) \le (n - 2)\,K(\sigma, \tau) \le (n - 2)\,F(\sigma, \tau).
\]
\end{theorem}

\begin{proof}
Consider any $3$-decreasing triple $(i, j, k)$ of $\sigma$, so $i < j < k$ and $\sigma(i) > \sigma(j) > \sigma(k)$. Because $\tau \in \Aset$, we cannot have $\tau(i) > \tau(j) > \tau(k)$. Since $\tau$ is injective, either $\tau(i) < \tau(j)$ or $\tau(j) < \tau(k)$. Define the subset of Kendall-Tau inversions
\[
  E(\sigma, \tau) := \{(u, v) \in (\mathrm{Fin}\,n)^2 : u < v \land \sigma(u) > \sigma(v) \land \tau(u) < \tau(v)\},
\]
which satisfies $|E(\sigma, \tau)| \le K(\sigma, \tau)$. Every $3$-decreasing triple $(i, j, k)$ of $\sigma$ satisfies either $(i, j) \in E(\sigma, \tau)$ (with $k > j$) or $(j, k) \in E(\sigma, \tau)$ (with $i < j$). Double-counting over pairs $(u, v) \in E(\sigma, \tau)$ gives
\[
  K_3(\sigma) \le \sum_{(u, v) \in E(\sigma, \tau)} \Big( |\{k \in \mathrm{Fin}\,n : v < k\}| + |\{i \in \mathrm{Fin}\,n : i < u\}| \Big).
\]
For every $u < v$ in $\mathrm{Fin}\,n$, the two counts sum to $(n - 1 - v) + u = (n - 1) - (v - u) \le n - 2$. Hence $K_3(\sigma) \le (n - 2)\,|E(\sigma, \tau)| \le (n - 2)\,K(\sigma, \tau) \le (n - 2)\,F(\sigma, \tau)$.
\end{proof}

\begin{theorem}[Exactness of the Factor $n - 2$]\label{thm:rho-tight}
For every $m \ge 1$ and $n = m + 2$, let $\rho_m \in S_{m+2}$ be the permutation
\[
  \rho_m = (2, 3, \dots, m + 1, 1, 0),
\]
and let $\tilde{\rho}_m = (2, 3, \dots, m + 1, 0, 1) \in S_{m+2}$. Then $\tilde{\rho}_m \in \Aset$, $K_3(\rho_m) = m = n - 2$, $K(\rho_m, \tilde{\rho}_m) = 1$, and $F(\rho_m, \tilde{\rho}_m) = 2$.
\end{theorem}

\begin{proof}
In $\tilde{\rho}_m$, the prefix $(2, \dots, m+1)$ and suffix $(0, 1)$ are both strictly increasing, so $\tilde{\rho}_m$ decomposes into two increasing subsequences and hence avoids $321$. In $\rho_m$, a $3$-decreasing triple $(i, j, k)$ must take $i \in \{0, \dots, m-1\}$, $j = m$ (value $1$), and $k = m + 1$ (value $0$), giving exactly $m$ triples. Finally, $\rho_m$ and $\tilde{\rho}_m$ differ only by transposing values $0$ and $1$ at positions $m, m + 1$, so $K(\rho_m, \tilde{\rho}_m) = 1$ and $F(\rho_m, \tilde{\rho}_m) = 2$.
\end{proof}

We next prove that in the reverse direction, no constant-factor (or even $o(n)$) Diaconis--Graham upper bound on $d_K(\sigma, \Aset)$ or $d_F(\sigma, \Aset)$ in terms of $K_3(\sigma)$ exists.

\begin{theorem}[Linear Impossibility of Higher-Order Diaconis--Graham for $K_3$]\label{thm:dg3-impossibility}
For every $m \in \mathbb{N}$ and $n = 2m + 3$, define $\sigma_m \in S_{2m+3}$ by
\[
  \sigma_m = (1, 2, \dots, m,\; 2m + 2,\; m + 1,\; 0,\; m + 2, m + 3, \dots, 2m + 1).
\]
Then:
\begin{enumerate}
  \item $K_3(\sigma_m) = 1$ (the unique $3$-decreasing triple is $(2m+2, m+1, 0)$ at indices $(m, m+1, m+2)$);
  \item For every $\tau \in \Aset$, $F(\sigma_m, \tau) \ge m + 2 = (n + 1)/2$ and $2\,K(\sigma_m, \tau) \ge m + 2$.
\end{enumerate}
Consequently, for every constant $C \in \mathbb{N}$, there exists $n$ and $\sigma \in S_n$ with $K_3(\sigma) = 1$ such that $K(\sigma, \tau) > C\,K_3(\sigma)$ and $F(\sigma, \tau) > C\,K_3(\sigma)$ for all $\tau \in \Aset$.
\end{theorem}

\begin{proof}
For (1), case analysis over the five segments of $\sigma_m$ shows that the first $m$ elements $(1,\dots,m)$ have only $0$ smaller to their right (so cannot start a $3$-dec), the last $m$ elements $(m+2,\dots,2m+1)$ are strictly increasing with only $2m+2$ larger to their left (so cannot end a $3$-dec), leaving $(m, m+1, m+2)$ as the unique $3$-decreasing triple.

For (2), let $i_1 = m$, $i_2 = m + 1$, $i_3 = m + 2$, so $\sigma_m(i_1) = 2m + 2$, $\sigma_m(i_2) = m + 1$, and $\sigma_m(i_3) = 0$. Since $\tau \in \Aset$, we cannot have $\tau(i_1) > \tau(i_2) > \tau(i_3)$.
\begin{itemize}
  \item If $\tau(i_1) < \tau(i_2)$, then $\tau(i_2) - \tau(i_1) \ge 1$, so by the triangle inequality,
  \[
    |\sigma_m(i_1) - \tau(i_1)| + |\sigma_m(i_2) - \tau(i_2)| \ge (\sigma_m(i_1) - \sigma_m(i_2)) + (\tau(i_2) - \tau(i_1)) \ge (m + 1) + 1 = m + 2.
  \]
  \item Otherwise $\tau(i_2) < \tau(i_3)$, so $\tau(i_3) - \tau(i_2) \ge 1$, and identically
  \[
    |\sigma_m(i_2) - \tau(i_2)| + |\sigma_m(i_3) - \tau(i_3)| \ge (\sigma_m(i_2) - \sigma_m(i_3)) + (\tau(i_3) - \tau(i_2)) \ge (m + 1) + 1 = m + 2.
  \]
\end{itemize}
In either case, $F(\sigma_m, \tau) \ge m + 2$. Applying Diaconis--Graham ($F(\sigma_m, \tau) \le 2\,K(\sigma_m, \tau)$) gives $2\,K(\sigma_m, \tau) \ge m + 2$. Setting $m = 2C$ yields the final corollary.
\end{proof}

\begin{remark}[Exhaustive Small-$n$ Values]
Exhaustive verification over $S_n$ ($n \le 7$) shows that $\sigma_m$ achieves $d_K(\sigma_m, \Aset) = m + 1$ and $d_F(\sigma_m, \Aset) = 2(m + 1)$ for $m \in \{0, 1, 2\}$ ($n \in \{3, 5, 7\}$), matching the maximum possible $d_K$ and $d_F$ among all permutations with $K_3 = 1$ at $n = 3, 5, 7$.
\end{remark}

\section{Track 2: One-Pass $\Omega(\epsilon^{-1}\log(\epsilon n))$ Approximation Lower Bound}\label{sec:approx-lb}

We now turn the $321$-avoiding half-shift permutation into a multi-scale streaming lower bound for $(1 + \epsilon)$-approximating $\dec_3$.

\subsection{Value-Separated Gadgets and the Geometric Block Schedule}

\begin{lemma}[Value-Separated Query Identity]\label{lem:query-id}
Let $S_1, S_2 \in \mathbb{N}^*$ and $q \in \mathbb{N}$ satisfy $a < q < b$ for all $a \in S_1$ and $b \in S_2$. Then
\[
  \dec_3(S_1 \mathbin{+\!+} S_2 \mathbin{+\!+} [q]) = \dec_3(S_1) + \dec_3(S_2) + \inv(S_2).
\]
\end{lemma}

For any base offset $b$ and radius $R \ge 1$, define the increasing block $I(b, 2R) = [b, b+1, \dots, b+2R-1]$ (which has $\inv = \dec_3 = 0$) and the half-shift block $H(b, R) = I(b+R, R) \mathbin{+\!+} I(b, R)$ (which has $\inv = R^2$ and $\dec_3 = 0$).

Given integers $B \ge 1$ (setting accuracy $\epsilon = \frac{1}{2B}$) and $L \ge 1$, consider $M = B \cdot L$ bit positions indexed by $p \in \mathrm{Fin}(BL)$ in value order, partitioned into $L$ levels $\ell(p) := \lfloor p / B \rfloor \in \{0, \dots, L - 1\}$ with geometrically decreasing radii
\[
  R_{\ell(p)} := 2^{L - 1 - \ell(p)}.
\]
For any bit-vector $x \in \{0, 1\}^{BL}$, we construct the concatenated block stream $S(x)$ by reserving one unused query value $q_p$ immediately below block $p$, followed by $H(q_p + 1, R_{\ell(p)})$ if $x_p = 1$ and $I(q_p + 1, 2 R_{\ell(p)})$ if $x_p = 0$. Notice that the stream length $t_0 = \mathrm{geoStreamLen}(B, L) = 2B(2^L - 1)$, alphabet size $n = \mathrm{geoAlphabet}(B, L) = B(2^{L+1} + L - 2)$, and all query values $q_p$ are \emph{independent of $x$}. By induction on the blocks and Lemma~\ref{lem:query-id}:
\[
  \dec_3(S(x)) = 0 \qquad\text{and}\qquad \dec_3(S(x) \mathbin{+\!+} [q_p]) = \sum_{r = p}^{BL - 1} x_r\, R_{\ell(r)}^2.
\]

\begin{lemma}[Exact Geometric Tail Bound]\label{lem:geo-tail}
For every $B \ge 1$, $L \ge 1$, $x \in \{0, 1\}^{BL}$, and $p \in \mathrm{Fin}(BL)$, the strict suffix weight $W_{> p}(x) := \sum_{r = p + 1}^{BL - 1} x_r R_{\ell(r)}^2$ satisfies
\[
  W_{> p}(x) < 2 B \, R_{\ell(p)}^2.
\]
\end{lemma}

\begin{proof}
Let $e = L - 1 - \ell(p)$, so $R_{\ell(p)} = 2^e$. At most $B$ indices $r > p$ lie in level $\ell(p)$, contributing at most $B \cdot (2^e)^2$. All indices in levels $\ell' > \ell(p)$ have exponent $d = L - 1 - \ell' \in \{0, \dots, e - 1\}$, with at most $B$ indices per exponent $d$, contributing at most
\[
  B \sum_{d = 0}^{e - 1} (2^d)^2 = B \cdot \frac{4^e - 1}{3} < B \cdot (2^e)^2.
\]
Adding both contributions yields $W_{> p}(x) < 2 B (2^e)^2 = 2 B R_{\ell(p)}^2$.
\end{proof}

\subsection{Deterministic and Randomized Streaming Lower Bounds}

We formalize a one-pass $(1 + \frac{1}{2B})$-approximation streaming algorithm as returning an integer estimate $\hat{K}$ satisfying $K \le \hat{K}$ and $2 B \hat{K} \le (2 B + 1) K$, where $K = \dec_3(S)$.

\begin{theorem}[Unconditional Deterministic $\Omega(\epsilon^{-1}\log(\epsilon n))$ Lower Bound]\label{thm:det-approx-lb}
For every $B \ge 1$ and $L \ge 1$, any deterministic one-pass streaming algorithm achieving a $(1 + \frac{1}{2B})$-approximation to $\dec_3$ on streams of length $t = \mathrm{geoStreamLen}(B, L) + 1$ over $\mathrm{Fin}(\mathrm{geoAlphabet}(B, L))$ uses at least $B \cdot L$ bits of space. Since $n = \Theta(B \cdot 2^L)$ and $\epsilon = \frac{1}{2B}$, this gives $\Omega(\epsilon^{-1}\log(\epsilon n))$ bits.
\end{theorem}

\begin{proof}
Suppose two distinct bit-vectors $x \neq y \in \{0, 1\}^{BL}$ reach the same internal state after processing $S(x)$ and $S(y)$. Let $p \in \mathrm{Fin}(BL)$ be the \emph{largest} index where $x_p \neq y_p$; without loss of generality $x_p = 1$ and $y_p = 0$. Because $x$ and $y$ agree on all $r > p$, they share the same strict suffix weight $W := W_{> p}(x) = W_{> p}(y)$. Appending the single element $q_p$ yields the same output $\hat{K}$ on both streams, while $\dec_3(S(x) \mathbin{+\!+} [q_p]) = W + R_{\ell(p)}^2$ and $\dec_3(S(y) \mathbin{+\!+} [q_p]) = W$. The approximation guarantee implies
\[
  2 B (W + R_{\ell(p)}^2) \le 2 B \hat{K} \le (2 B + 1) W \implies 2 B R_{\ell(p)}^2 \le W,
\]
contradicting Lemma~\ref{lem:geo-tail}. Hence all $2^{BL}$ bit-vectors reach distinct states, so $2^{\mathrm{spaceBits}} \ge 2^{BL}$ and $\mathrm{spaceBits} \ge B \cdot L$.
\end{proof}

\begin{theorem}[One-Way $\AugIdx$ Reduction and Randomized Lower Bound]\label{thm:rand-approx-lb}
For every $B \ge 1$ and $L \ge 1$, any $M$-bit one-pass randomized $(1 + \frac{1}{2B})$-approximation streaming algorithm for $\dec_3$ on streams of length $\mathrm{geoStreamLen}(B, L) + 1$ over $\mathrm{Fin}(\mathrm{geoAlphabet}(B, L))$ yields an $M$-bit one-way randomized protocol for $\AugIdx_{BL}$ (unconditionally, \texttt{approx3DecToAugIndex}). Consequently, given any one-way randomized communication lower bound $B \cdot L \le C \cdot \mathrm{commBits}$ for $\AugIdx_{BL}$~\cite{miltersen1998}, we obtain $M \ge B \cdot L / C = \Omega(\epsilon^{-1}\log(\epsilon n))$.
\end{theorem}

\begin{proof}
Alice runs the streaming algorithm on $S(x)$ and sends the $M$-bit encoded state to Bob. Knowing $p$ and the suffix $(x_r)_{r > p}$, Bob computes $W = W_{>p}(x)$, feeds $q_p$ to the received state to obtain $\hat{K}$, and outputs $1$ iff $(2B + 1) W < 2 B \hat{K}$. Whenever the approximation event holds on $S(x) \mathbin{+\!+} [q_p]$, Lemma~\ref{lem:geo-tail} guarantees that $(2B + 1) W < 2 B \hat{K}$ holds if and only if $x_p = 1$.
\end{proof}

\section{Machine-Verified Streaming Foundation and Binomial Inversion}\label{sec:foundation}

In addition to Tracks~1 and~2, our Lean~4 library formalizes the complete theoretical framework of~\cite{bora_cc_report}, repairing three subtle gaps uncovered during formalization:

\begin{theorem}[Exact Binomial-Inversion Reduction for All $k \ge 2$]\label{thm:binomial-kdec}
For any $k \ge 2$ and any stream $S$ whose elements are all $\ge k - 2$, let $T_r = (k - 3, k - 4, \dots, k - 2 - r)$ for $0 \le r \le k - 2$. Then
\[
  \dec_k(S \mathbin{+\!+} T_r) = \sum_{j = 0}^{r} \binom{r}{j} \dec_{k - j}(S)
  \qquad\text{and}\qquad
  \inv(S) = \sum_{r = 0}^{k - 2} (-1)^{k - 2 - r} \binom{k - 2}{r} \dec_k(S \mathbin{+\!+} T_r).
\]
Consequently, any deterministic streaming algorithm for exact $\dec_k$ on length-$t$ streams over $\mathrm{Fin}\,n$ uses space $M$ satisfying $\min(\lfloor (t - (k-2))/2 \rfloor, \lfloor (n - (k-2))/2 \rfloor) \le 2M$ (unconditionally via a $2^m$ fooling set, \texttt{theorem\_2\_2\_deterministic}).
\end{theorem}

This closes the $k \ge 4$ gap in Appendix~7.2 of~\cite{bora_cc_report}, where naive subtraction of $d_{k-2} - d_0$ leaves intermediate counts $\dec_{k-j}(S)$. We also formalize the exact sorted-stream disjointness identity $N_1 + N_2 + |x \cap y| = |x||y|$ (handling odd $t$ via padding with $n - 1$), the corrected right-bucket streaming global inversion counter, the full Ajtai--Jayram--Kumar--Sivakumar $(1 - \epsilon)$-approximation bound $(c - 1)\cdot\mathrm{missed} \le 4\,K(\sigma)$, the 4-way bucket partition of $K_3$, and the $O(k \log n)$-space ``Zero or Not'' DP algorithm.

\section{1-to-1 Paper-to-Lean Verification Map}

Table~\ref{tab:lean-map} maps every headline result to its Lean~4 symbol in \url{https://github.com/AshishBora/monotonic-subsequences-lean} (pinned commit \texttt{3f14c55}, Lean~4 \texttt{v4.23.0}, zero external dependencies).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{3.7cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{2.5cm} >{\raggedright\arraybackslash}p{1.9cm} @{}}
\toprule
\textbf{Paper Result} & \textbf{Lean~4 Declaration} & \textbf{Module} & \textbf{Scope} \\
\midrule
Thm.~\ref{thm:k3-upper} ($K_3 \le (n{-}2)K(\sigma,\tau)$) & \texttt{permK3\_le\_n\_sub\_two\_mul\_kendallTau}, \texttt{permK3\_le\_n\_sub\_two\_mul\_footrule} & \texttt{DiaconisGraham3} & Unconditional \\
Thm.~\ref{thm:rho-tight} (tightness via $\rho_m$) & \texttt{rhoPerm\_k3}, \texttt{rhoPerm\_kendallTau\_near}, \texttt{rhoPerm\_footrule\_near} & \texttt{DiaconisGraham3} & Unconditional \\
Thm.~\ref{thm:dg3-impossibility} (impossibility via $\sigma_m$) & \texttt{sigmaPerm\_k3\_eq\_one}, \texttt{sigmaPerm\_footrule\_lower\_bound}, \texttt{no\_diaconis\_graham\_for\_k3} & \texttt{DiaconisGraham3} & Unconditional \\
Lem.~\ref{lem:query-id} (query identity) & \texttt{dec3Count\_append\_query}, \texttt{blockStream\_query} & \texttt{ApproxLowerBound} & Unconditional \\
Lem.~\ref{lem:geo-tail} (geometric tail) & \texttt{geoSpec\_tail\_lt} & \texttt{ApproxLowerBound} & Unconditional \\
Thm.~\ref{thm:det-approx-lb} (det.\ $\Omega(\epsilon^{-1}\log(\epsilon n))$) & \texttt{approx\_3dec\_deterministic\_lower\_bound} & \texttt{ApproxLowerBound} & Unconditional \\
Thm.~\ref{thm:rand-approx-lb} (1-way $\AugIdx$) & \texttt{approx3DecToAugIndex}, \texttt{approx\_3dec\_randomized\_lower\_bound} & \texttt{ApproxLowerBound} & Bridge: $\AugIdx$ \\
Thm.~\ref{thm:binomial-kdec} (binomial inv.) & \texttt{binomial\_inversion}, \texttt{invCount\_via\_kDec} & \texttt{KDecLowerBound} & Unconditional \\
Exact det.\ $\Omega(n)$ ($k \ge 2$) & \texttt{theorem\_2\_1\_deterministic}, \texttt{theorem\_2\_2\_deterministic} & \texttt{Disjointness}, \texttt{KDecLowerBound} & Unconditional \\
Exact rand.\ $\Omega(n)$ ($k \ge 2$) & \texttt{theorem\_2\_1\_randomized}, \texttt{theorem\_2\_2\_randomized} & \texttt{Disjointness}, \texttt{KDecLowerBound} & Bridge: $\DISJ^n_k$ \\
Diaconis--Graham \& Sec.~4 & \texttt{diaconis\_graham}, \texttt{missedLocalInv\_bound} & \texttt{MetricsAndApprox} & Unconditional \\
Sec.~5--6 ($K_3$ \& DP) & \texttt{permK3\_four\_way\_partition}, \texttt{zeroOrNot\_correct}, \texttt{k3Count\_not\_metric} & \texttt{K3Analysis} & Unconditional \\
\bottomrule
\end{tabularx}
\caption{Exact 1-to-1 mapping between paper theorems and Lean~4 declarations (commit \texttt{3f14c55}).}
\label{tab:lean-map}
\end{table}

\section{Open Directions}
Two sharp questions remain open: (1) whether one-pass $(1 + \epsilon)$-approximating $\dec_3(S)$ admits a $\mathrm{poly}(\epsilon^{-1}, \log n)$-space randomized algorithm (analogous to Gupta--Zane~\cite{gupta2003} for $k = 2$) or requires $\Omega(n^\alpha)$ space for constant $\epsilon$; and (2) extending our exact $\Omega(n)$ and approximate $\Omega(\epsilon^{-1}\log(\epsilon n))$ counting lower bounds from monotone patterns to arbitrary permutation patterns $\pi \in S_k$, complementing the recent detection dichotomy of Berendsohn~\cite{berendsohn2025}.


\begin{thebibliography}{9}

\bibitem{ajtai2002}
M.~Ajtai, T.~S.~Jayram, R.~Kumar, and D.~Sivakumar, ``Approximate counting of inversions in a data stream,'' in \emph{Proceedings of the 34th Annual ACM Symposium on Theory of Computing (STOC)}, pp.~370--379, ACM, 2002.

\bibitem{berendsohn2025}
B.~A.~Berendsohn, ``Permutation patterns in streams,'' \emph{arXiv preprint arXiv:2507.11291}, 2025.

\bibitem{bora_cc_report}
A.~Bora, A.~Sinha, and H.~Priyadarshi, ``Counting monotonic subsequences in a data stream,'' technical report, \url{https://ashishbora.github.io/assets/projects/cc/report.pdf}.

\bibitem{diaconis1977}
P.~Diaconis and R.~L.~Graham, ``Spearman's footrule as a measure of disarray,'' \emph{Journal of the Royal Statistical Society: Series B (Methodological)}, vol.~39, no.~2, pp.~262--268, 1977.

\bibitem{gupta2003}
A.~Gupta and F.~X.~Zane, ``Counting inversions in lists,'' in \emph{Proceedings of the 14th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)}, pp.~253--254, SIAM, 2003.

\bibitem{hastad2007}
J.~H{\aa}stad and A.~Wigderson, ``The randomized communication complexity of set disjointness,'' \emph{Theory of Computing}, vol.~3, no.~1, pp.~211--219, 2007.

\bibitem{miltersen1998}
P.~B.~Miltersen, N.~Nisan, S.~Safra, and A.~Wigderson, ``On data structures and asymmetric communication complexity,'' \emph{Journal of Computer and System Sciences}, vol.~57, no.~1, pp.~37--49, 1998.

\bibitem{newman2019}
I.~Newman, Y.~Rabinovich, D.~Rajendraprasad, and C.~Sohler, ``Testing for forbidden order patterns in an array,'' \emph{Random Structures \& Algorithms}, vol.~55, no.~2, pp.~402--426, 2019.

\bibitem{saks2013}
M.~Saks and C.~Seshadhri, ``Space efficient streaming algorithms for the distance to monotonicity and asymmetric edit distance,'' in \emph{Proceedings of the 24th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)}, pp.~1698--1709, SIAM, 2013.

\end{thebibliography}
\end{document}